\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,top=25mm,bottom=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163C51}
\definecolor{teal}{HTML}{006C6A}
\definecolor{mute}{HTML}{45616C}
\usepackage[unicode,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={A counterexample to Young's conjectured uniform bound for cubic exponential sums},pdfauthor={},pdfkeywords={cubic sums, Poisson summation, Mordell equations, stationary phase}}
\makeatletter
\def\ps@hall{%
 \def\@oddhead{\vbox{\color{ink}\small\hbox to\textwidth{\textsc{Cubic exponential sums}\hfil Young's uniform bound}\vskip 4pt\hrule height .25pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot
 \def\sectionmark##1{}\def\subsectionmark##1{}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\R}{\mathbb R}
\newcommand{\wh}{\widehat}
\newcommand{\one}{\mathbf1}
\newcommand{\norm}[1]{\left\|#1\right\|}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{ink}A counterexample to Young's conjectured\\[4pt]
uniform bound for cubic exponential sums\par}
\vspace{7pt}
{\small\color{mute}18 December 2026}
\end{center}

\begin{abstract}
We disprove the uniform estimate (3.4) for nonsquare parameters in Conjecture 3.1 of M. P. Young's preprint on Mordell's equation (arXiv:1405.7022v1). For $D$ of order $Y$, two applications of Poisson summation expose a cubic stationary point. It gives a positive first moment of order $Y^{7/6}$ over nonsquare $D$ and explains the bias observed by Young. We obtain a two-term asymptotic with a secondary term of order $Y^{9/8}$ whose coefficient depends on the sign of $D$. We also prove a uniform estimate on shorter intervals. The counterexamples have varying $D$ and leave the fixed-parameter estimate open.
\end{abstract}

\section{The conjecture and the main result}
In his study of integral solutions of Mordell's equation in constrained
ranges, Young introduced the real sums \cite[(3.3)--(3.4)]{young}
\begin{equation}\label{eq:def}
 S(D;3\ell)=\sum_{\substack{x\bmod 3\ell\\4x^2\equiv D\bmod 3\ell}}
 e\left(\frac{4x^3-3Dx}{27\ell^2}\right),\qquad
 F(D;Y)=\sum_{1\le\ell\le Y}\frac{S(D;3\ell)}{\sqrt\ell}.
\end{equation}
Here $e(t)=\exp(2\pi i t)$, $D\in\Z$ and $Y\ge1$. Negation
of $x$ pairs conjugate summands. We write $\mathcal S$ for the
set of integer squares, including zero.

Conjecture~3.1, equation (3.4) of the arXiv version, predicts
\[
           F(D;Y)\ll_\eps Y^\eps
      \qquad(D\notin\mathcal S,\ |D|\ll Y^{1+\eps})
\]
uniformly in $D$. We will only need $1\le D\le Y$ to contradict
this bound. In the discussion of his Figure~1, Young also asked
whether $F(D;Y)$ is positive on average over nonsquares
\cite[p.~12]{young}. The same stationary point answers this
question for the ranges below.

\begin{thm}\label{t:basic}
For $\sigma\in\{1,-1\}$, as $Y\to\infty$,
\begin{equation}\label{eq:basic}
  \sum_{\substack{1\le d\le Y\\\sigma d\notin\mathcal S}}
           F(\sigma d;Y)
   =c_0Y^{7/6}+c_\sigma Y^{9/8}+O_\eps(Y^{1+\eps}),
\end{equation}
where
\[
 c_0=\frac43\Gamma(1/3)(8\pi/27)^{-1/3}\cos(\pi/6)
          =3.16815741769\ldots .
\]
The secondary constants $c_+=-2.12594038\ldots$ and
$c_-=-2.77767496\ldots$ are given in \eqref{eq:constant} below.
\end{thm}

Since $7/6>9/8$, the sum in \eqref{eq:basic} tends to infinity
after division by $Y$. In particular the proposed uniform bound
fails for every fixed $\eps<1/6$.

\medskip
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11L07. Secondary 11P21, 41A60.}

\newpage
\section{A short proof of the counterexample}\label{s:shortproof}
We first prove the failure of uniformity independently of the
sharp cutoff analysis. We use the Fourier convention
$\wh W(\xi)=\int_\R W(v)e(-v\xi)\,dv$.

\paragraph{Completion and Poisson summation.}
For every integer $D$ we have
\begin{equation}\label{eq:complete}
 S(D;3\ell)=\frac1{3\ell}\sum_{x\bmod9\ell^2}
 e\left(\frac{4x^3}{27\ell^2}-\frac{Dx}{9\ell^2}\right).
\end{equation}
The phase is periodic modulo $9\ell^2$. Writing $x=x_0+3\ell t$
adds $(4x_0^2-D)t/(3\ell)$ modulo one to the phase at $x_0$.
Summing over $t\bmod3\ell$ gives \eqref{eq:complete} by
orthogonality. This also verifies independence of the representative
$x_0$ in \eqref{eq:def}.

For smooth compactly supported $W$ let
$A_\ell(W)=\sum_{D\in\Z} W(D)S(D;3\ell)$. Poisson summation in
$D$ replaces the weight by
$\sum_{k\in\Z}\wh W(k+x/(9\ell^2))$. Put $n=x+9\ell^2k$ and
apply Poisson summation in $n$, rescaling the integration variable
by $\ell$. Thus
\begin{align}
 A_\ell(W)
   &=\frac{1}{3\ell}\sum_{n\in\Z}
           \wh W\left(\frac{n}{9\ell^2}\right)
                    e\left(\frac{4n^3}{27\ell^2}\right)\label{eq:one}\\
   &=\frac13\sum_{m\in\Z}\int_{\R}
      \wh W\left(\frac{z}{9\ell}\right)
                  e\big(\ell(4z^3/27-mz)\big)\,dz .\label{eq:two}
\end{align}
Both applications are to Schwartz functions.

\paragraph{Removing square parameters.}
For $D\ne0$ the number of roots of $4x^2\equiv D\bmod q$ is
$O(\tau(q)\sqrt{\gcd(D,q)})$, where $\tau$ counts divisors.
Indeed at a prime power either the right side is zero or its
valuation must be even. In the second case divide out the corresponding
power and count unit roots, at most two at odd primes and four at
two. Passing from $2x$ to $x$ costs at most a factor two.
Since $\gcd(D,3\ell)\le3\gcd(D,\ell)$ we have
\[
 \sum_{\ell\le 2Y}\frac{\sqrt{\gcd(D,\ell)}}{\sqrt\ell}
  \le\sum_{d\mid |D|}\sum_{k\le2Y/d}\frac{1}{\sqrt k}
  \ll \sqrt Y\,\tau(|D|).
\]
For $D=0$ the root count is at most $2\sum_{r^2\mid q}r$.
Using $r^2\mid3\ell\Rightarrow (r/\gcd(r,3))^2\mid\ell$
and summing over $r$ costs $O(\sqrt Y\log(2Y))$ with the
weight $\ell^{-1/2}$. Thus for $|D|\ll Y$,
\begin{equation}\label{eq:trivial}
        \sum_{\ell\le2Y}\frac{|S(D;3\ell)|}{\sqrt\ell}
                     \ll_\eps Y^{1/2+\eps}.
\end{equation}
There are $O(\sqrt H)$ squares in any interval of length $H\ge1$.
Their total contribution there is $O_\eps(\sqrt{HY}\,Y^\eps)$.

\newpage
\paragraph{The cubic stationary point.}
Define
\begin{equation}\label{eq:J}
                J(t)=\int_\R e(4z^3/27-tz/9)\,dz .
\end{equation}
Truncations at $\pm R$ are uniformly bounded in $t,R$ by
the third derivative test for oscillatory integrals. Their
derivatives in $t$ are bounded for $|t|\le1$ by integration
by parts on the tails, since $z/(4z^2/9-t/9)=O(1/|z|)$
there with integrable derivative. Thus $J$ is bounded,
$J(t)-J(0)=O(|t|)$ near zero, and substitution of $z^3$ on
the positive half-line gives $2J(0)=c_0$.

For $m=0$ in \eqref{eq:two}, insert the Fourier transform
and put $z=\ell^{-1/3}u$. The integral before the factor
$1/3$ becomes
\begin{equation}\label{eq:air}
       \ell^{-1/3}\int_\R W(v)J(v/\ell^{4/3})\,dv .
\end{equation}
One can first truncate in $u$ and then use the uniform bound
above. This frequency has a stationary point at zero where the first two derivatives vanish and
the third is nonzero, whereas each positive frequency has two ordinary quadratic
stationary points.

\begin{prop}\label{p:smooth}
If $w$ is a fixed nonnegative smooth function supported in
$(1/2,1)$ with positive integral, then
\begin{align*}
 &\sum_{D\notin\mathcal S}w(D/Y)\big(F(D;2Y)-F(D;Y)\big)\\
 &\hspace{25mm}=c_0(2^{1/6}-1)Y^{7/6}\int_\R w(v)\,dv
                                      +O_{w,\eps}(Y^{1+\eps}).
\end{align*}
\end{prop}
\begin{proof}
Take $W(v)=w(v/Y)$ and $Y<\ell\le2Y$. Equation
\eqref{eq:air} equals
$Y\ell^{-1/3}J(0)\int w+O_w(Y^2\ell^{-5/3})$.
For all other frequencies together the integrals in
\eqref{eq:two} are $O_w(Y\ell^{-1/2})$ in absolute sum.
Indeed after extracting $Y$ the amplitudes
$\wh w(Yz/(9\ell))$ are uniformly Schwartz. For $m>0$ the
stationary points are $\pm(3/2)\sqrt m$ and the curvature
before the factor $\ell$ has size $\sqrt m$ there.
The second derivative test on fixed relative neighbourhoods
gives $O_{A,w}(\ell^{-1/2}(1+m)^{-A})$ for each $A$ by rapid
decay. Off these neighbourhoods, and everywhere for $m<0$,
the absolute phase derivative before the factor $\ell$ is
$\gg |m|+z^2$. Two integrations by parts give a summable
$O_w(\ell^{-2}|m|^{-2})$ bound.

Multiply by $1/(3\sqrt\ell)$, sum in $\ell$, and use
$\sum_{Y<\ell\le2Y}\ell^{-5/6}=6(2^{1/6}-1)Y^{1/6}+O(Y^{-5/6})$.
The errors from the zero and nonzero frequencies are respectively
\[
  \ll_w Y^2\sum_{Y<\ell\le2Y}\ell^{-13/6}\ll Y^{5/6},
  \qquad
  \ll_w Y\sum_{Y<\ell\le2Y}\ell^{-1}\ll Y .
\]
Removing squares costs $O_{w,\eps}(Y^{1+\eps})$
by \eqref{eq:trivial}.
\end{proof}
The proposed bound at both $Y$ and $2Y$ would give only
$O_{w,\eps}(Y^{1+\eps})$ on the left. This proves the
counterexample with positive nonsquares of order $Y$.
It does not settle the estimate for an individual fixed $D$,
the $D=0$ formula (3.5), or the other conjectures in \cite{young}.

\newpage
\section{Sharp cutoffs and shorter intervals}
For $\sigma=\pm1$ set $c_\sigma=2B_\sigma/9$, where
\begin{align}
 B_\sigma
 &=\int_0^\infty \big(J(\sigma t)-J(0)\big)t^{-9/8}\,dt
       \label{eq:constant}\\
 &=\frac23\Gamma(-1/8)(2\pi/9)^{1/8}
       \Gamma(3/8)(8\pi/27)^{-3/8}
              \cos\big(\pi(3+\sigma)/16\big).\nonumber
\end{align}
The integral converges absolutely by the bounds on $J$.
For the evaluation replace $J$ by its truncation to $|z|\le R$.
The same bounds permit dominated convergence as $R\to\infty$.
With $\alpha=1/8$, at each fixed $z\ne0$ the inner integral is
\[
 \int_0^\infty\big(e(-\sigma tz/9)-1\big)t^{-1-\alpha}\,dt
 =\Gamma(-\alpha)(2\pi |z|/9)^\alpha
                \exp(i\pi\alpha\sigma\sgn(z)/2).
\]
This follows from integration by parts and the gamma integral,
or by first adding an exponential damping. Interchanging integrals
at finite $R$ is justified by absolute convergence. Integrate
against $e(4z^3/27)$ and pair the two signs. Substituting $z^3$
on the positive half-line gives \eqref{eq:constant}.

\begin{thm}\label{t:short}
Fix $C>0$. Let $I$ be an interval of length $H\ge1$ in $[-C Y,C Y]$ on one
side of zero, with sign $\sigma$. Endpoints may be included or
excluded. Uniformly in $I$, for $Y\ge2$,
\begin{equation}\label{eq:short}
 \sum_{\substack{D\in I\cap\Z\\D\ \mathrm{nonsquare}}} F(D;Y)
   =c_0 H Y^{1/6}+\frac{B_\sigma}{4}\int_I |v|^{1/8}\,dv
       +O_{C,\eps}\left(Y^\eps(\sqrt{Y H}+Y^{3/4})\right).
\end{equation}
\end{thm}
Thus the leading term prevails for $H\ge Y^{2/3+\theta}$ with
any fixed $\theta>0$. Taking $I=(0,Y]$ or $[-Y,0)$ and using
$\int_0^Y v^{1/8}\,dv=(8/9)Y^{9/8}$ proves
Theorem~\ref{t:basic} with
$c_\sigma=2B_\sigma/9$. By \eqref{eq:trivial}, in either interval
of Theorem~\ref{t:basic} at least $\gg_\eps Y^{2/3-\eps}$ terms
are greater than $\tfrac12 c_0 Y^{1/6}$.

\paragraph{Smoothing the endpoints.}
Take $\Delta=Y^{1/4}$. If $H<\Delta$, the sum is $O_\eps(Y^{3/4+\eps})$ by
\eqref{eq:trivial} and both displayed terms fit in the error. Otherwise let $W=\one_I*\psi_\Delta$ with
$\psi_\Delta(v)=\Delta^{-1}\psi(v/\Delta)$ for a fixed smooth
nonnegative $\psi$ supported in $[-1,1]$ of integral one.
By \eqref{eq:trivial}, the left side of \eqref{eq:short} equals
\[
 \sum_{\ell\le Y}\frac{A_\ell(W)}{\sqrt\ell}
       +O_{C,\eps}\big(Y^\eps(\sqrt{YH}+\Delta\sqrt Y)\big).
\]
Here and below constants may depend on $C,\psi$. The Fourier bound
\[
 |\wh W(\xi)|\ll_A \min(H,|\xi|^{-1})(1+\Delta|\xi|)^{-A}
\]
and \eqref{eq:one} give $A_\ell(W)\ll H/\ell+\ell\log(2Y)$.
For $L_0=C_1\sqrt Y$ with $C_1$ sufficiently large,
$\ell\le L_0$ contributes $O(H+Y^{3/4}\log(2Y))$, within our error.
We can assume $Y$ sufficiently large in terms of $C_1$.

We now estimate the terms from \eqref{eq:two} for $\ell>L_0$.
The zero frequency gives the displayed main terms of
\eqref{eq:short}. The others will be bounded after summing
over $\ell$.

\newpage
\section{The zero frequency}
For $L_0<\ell\le Y$, the $m=0$ contribution to
$A_\ell(W)/\sqrt\ell$ in \eqref{eq:two} is
\[
        \frac13\ell^{-5/6}\int W(v)J(v/\ell^{4/3})\,dv.
\]
Replacing $W$ by $\one_I$ here costs $O(\Delta Y^{1/6})$
in the sum. We can next replace the sum by the integral in the
continuous variable $l$. Indeed
\[
 \left|\frac{d}{dl}
     \left(l^{-5/6}\int_I J(v/l^{4/3})\,dv\right)\right|
                           \ll Y l^{-11/6}.
\]
For this bound change variables to $v/l^{4/3}$ before
differentiating and use boundedness of $J$ at the endpoints.
The resulting discretization error is $O(YL_0^{-5/6})$,
including the endpoints.

The integral may be extended down to $l=0$ at cost
$O(Y^{3/4}\log(2Y))$. To see this, use
\begin{equation}\label{eq:primitive}
     \left|\int_I J(v/l^{4/3})\,dv\right|
       \ll l^{4/3}\log(2+Y/l^{4/3}).
\end{equation}
For an interval $[a,b]$ in the argument of $J$, integrate first
over that argument for a finite truncation in $z$. For $|z|\le1$
use $\min(b-a,O(|z|^{-1}))$. Outside, the two endpoint phases
$4z^3/27-az/9$ and $4z^3/27-bz/9$ have uniformly bounded
integrals on arbitrary intervals by the third derivative test.
Partial summation with $1/z$ gives a bounded contribution.
This proves \eqref{eq:primitive} on passing to the limit.

The constant part $J(0)$ of $J(v/l^{4/3})$ contributes
$c_0 H Y^{1/6}$. For the difference from that constant,
extend the integral in $l$ to infinity at cost
\[
           \ll H Y\int_Y^\infty l^{-13/6}\,dl
               \ll H Y^{-1/6}.
\]
This is admissible since $H\ll Y$. With
$t=|v|/l^{4/3}$ the remaining term is
\[
 \frac13\int_I \frac34 |v|^{1/8}
       \int_0^\infty \big(J(\sigma t)-J(0)\big)t^{-9/8}\,dt\,dv
       =\frac{B_\sigma}{4}\int_I |v|^{1/8}\,dv .
\]
The absolute convergence used in \eqref{eq:constant} justifies
the interchange. This accounts for both main terms.

\section{A bound for the other stationary phases}
We will use Young's proved Theorem 1.1 in \cite{young}. In terms
of the distance to the nearest integer it gives
\begin{equation}\label{eq:near}
 \#\{Z^2\le m<4Z^2:\norm{m^{3/2}}\le \lambda\}
               \ll_\eps Z^\eps(Z+\lambda Z^2)
\end{equation}
for $Z\ge1$, $0\le\lambda\le1$. Indeed for the nearest integer $n$
we have $n\asymp Z^3$ and $|n^2-m^3|\ll\lambda Z^3$.
A bounded number of dyadic intervals for $n$ suffices. Here $N\asymp Z^3$ and $X\asymp 1+\lambda Z^3$ in Young's notation,
so $XN^{-1/3}+N^{1/3+\eps}$ suffices after adjusting $\eps$.
The estimate includes squares, which also give the result directly when
$\lambda=0$.

\begin{lem}\label{l:phase}
For $L_0\le L\le Y$, $Z\ge1$ and $|v|\le C Y$ put
\[
 G_v(l)=G_{v,m}(l)=l\left(m+\frac{v}{9l^2}\right)^{3/2}
\]
for $l\in[L,2L]$ and $m\in[Z^2,4Z^2)$. Then
\begin{align*}
 \sum_{Z^2\le m<4Z^2}\max_{J'\subset[L,2L]}
  \left|\sum_{\ell\in J'\cap\Z}e(G_v(\ell))\right|
 &\ll_\eps (LZ)^\eps
      \left(LZ+Z^2+Z^2\sqrt{|v|Z/L}\right),
\end{align*}
where the maximum runs over intervals.
\end{lem}

\begin{proof}
Set $b=v/(9l^2)$ and $V=|v|Z/L$. Choose $C_1$ so that
$|b|\le1/100$. We have
\[
 G_v'(l)=(m-2b)\sqrt{m+b}=m^{3/2}+O(V/L),\qquad
 G_v''(l)=\frac{v(m+2b)}{3l^3\sqrt{m+b}}.
\]
The first derivative is monotone. If
$\lambda=\norm{m^{3/2}}>C_2(1+V)/L$ with $C_2$ large enough,
the first derivative bound gives $O(1/\lambda)$ for the inner sum.
For $\lambda\asymp u$, \eqref{eq:near}
bounds the aggregate by $O_\eps(Z^\eps(Z/u+Z^2))$.
Summing the dyadic ranges $u\gg 1/L$ gives
$O_\eps(Z^\eps(LZ+Z^2\log(2L)))$.

The number of remaining $m$ is
\[
       \ll_\eps Z^\eps\left(Z+Z^2/L+Z^2\min(1,V/L)\right).
\]
We may use the trivial bound $O(L)$ on the first two terms in
this estimate. If $V>0$, then $|G_v''|\asymp V/L^2$ and the
second derivative bound gives $O(L/\sqrt V+\sqrt V)$, usable
on the last term. This is valid since the smaller of the two
bounds holds for every such $m$. Now
$\min(1,V/L)(L/\sqrt V+\sqrt V)\le 2\sqrt V$.
For $V=0$ there is no last term.
\end{proof}

\section{The nonzero frequencies}
Split $L_0<\ell\le Y$ into intervals in $[L,2L]$ and
$|m|\ge1$ into ranges $Z^2\le |m|<4Z^2$ with dyadic $Z$.
Use two representations of the amplitude in \eqref{eq:two}.
For $Z\le L/H$ take
\[
 \wh W(z/(9\ell))=\wh\psi(\Delta z/(9\ell))
                          \int_I e(-vz/(9\ell))\,dv .
\]
For $Z>L/H$ write $I$ with endpoints $v_1<v_2$ and replace the
integral by
\[
             \frac{9\ell}{2\pi i z}
                  \big(e(-v_1 z/(9\ell))-e(-v_2 z/(9\ell))\big).
\]
Use the latter expression only with a smooth cutoff $\chi(z)$
equal to zero for $|z|\le1/2$ and one for $|z|\ge1$.
The complementary part is estimated using the first expression.
There the derivative of the phase after removing $\ell$
is bounded away from zero by a constant times $|m|$, so repeated
integration by parts saves arbitrary powers of $\ell |m|$,
before the factor $H$.

\paragraph{Stationary phase with the endpoint inside the phase.}
Write $a=0$ for the integral representation and $a=1$ for the
endpoint representation. Put $b_0(z)=1$, $b_1(z)=\chi(z)/z$,
$\nu=m+v/(9\ell^2)$ and consider
\[
 I_a=\int_\R b_a(z)\wh\psi(\Delta z/(9\ell))
                         e\big(\ell(4z^3/27-\nu z)\big)\,dz .
\]
For $m>0$ the two stationary points are $z_\pm=\pm(3/2)\sqrt\nu$.
Stationary phase gives
\begin{align}
 I_a&=
 \sum_{\pm}\frac{b_a(z_\pm)\wh\psi(\Delta z_\pm/(9\ell))}
               {\sqrt{\ell(4/3)\sqrt\nu}}
                  e\big(\mp G_v(\ell)\pm1/8\big)
           +O(\ell^{-3/2}Z^{-7/2-a}).\label{eq:sp}
\end{align}
For $m<0$ the same error bound holds with no main terms.

For details, use compact smooth cutoffs to isolate fixed relative
neighbourhoods of the critical points. On putting $z=Zs$ the large
parameter is $\ell Z^3$, the second derivative of the rescaled phase
there is bounded away from zero, and the rescaled amplitude and each
fixed number of its derivatives are $O_A(Z^{-a}(1+\Delta Z/L)^{-A})$.
The first remainder term is
$O(Z^{1-a}(\ell Z^3)^{-3/2})$ by one-dimensional stationary phase.
Off these neighbourhoods the derivative before the factor $\ell$
has size $\gg Z^2+z^2$. On $|z|\le1$ three integrations by parts
give $O((\ell Z^2)^{-3})$. On smooth dyadic pieces $|z|\asymp R\ge1$,
rescale the interval to unit size. Three integrations give a bound
$O(R^{1-a}(\ell R(Z^2+R^2))^{-3})$, summable within \eqref{eq:sp}.
These arguments also apply to the negative $m$ case.
For the derivative tests and the smooth stationary phase
expansion see \cite{gk} and \cite[\S8]{bky}, respectively.

The errors of \eqref{eq:sp} are summable after multiplying by
$\ell^{-1/2}$ and either $H$ or $O(\ell)$ and summing over the
$O(Z^2)$ values of $m$ per range. They cost
$O(H/\sqrt Y+\log(2Y))$ in total. In the main terms, the amplitude
before the exponential in \eqref{eq:sp}, together with $\ell$ times
its derivative in $\ell$, is
\[
           \ll_A L^{-1/2}Z^{-1/2-a}(1+\Delta Z/L)^{-A}.
\]
This follows directly by differentiation since $\nu\asymp Z^2$,
$|\ell\,d\nu/d\ell|\ll1$, and $\wh\psi$ is Schwartz.

\paragraph{Summing the main terms.}
For each $v$ use partial summation in $\ell$ and
Lemma~\ref{l:phase}. Include the outside factor $\ell^{-1/2}$.
The integral representation costs $H L^{-1}Z^{-1/2}$ times the
lemma's bound and the rapid decay factor. The endpoint
representation costs $O(Z^{-3/2})$ times those same bounds.
Thus the contribution of this dyadic pair is
\[
 \ll_{A,\eps} (LZ)^\eps\min(1,HZ/L)
         \left(L Z^{-1/2}+Z^{1/2}+\sqrt{Y/L}\,Z\right)
                (1+\Delta Z/L)^{-A}.
\]
For example, the last expression comes from multiplying
$Z^{-3/2}$ by $Z^2\sqrt{Y Z/L}$ in the endpoint case.
The first term sums geometrically on either side of $Z=L/H$,
giving $O(\sqrt{LH})$ apart from small powers.
The last two sum to $O((L/\Delta)^{1/2}+\sqrt{Y L}/\Delta)$
with the same convention. Summing in $L$ and adjusting $\eps$
bounds all the nonzero frequencies by
\[
                  \ll_\eps Y^\eps(\sqrt{YH}+Y/\Delta).
\]
With the chosen $\Delta$, this completes the proof of
Theorem~\ref{t:short}.

\newpage
\section{A finite comparison}
For orientation, the table gives $Y^{-1}$ times the sum in
Theorem~\ref{t:basic}. Each adjoining column gives
$c_0Y^{1/6}+c_\sigma Y^{1/8}$ for the same sign. For $D>0$
the square parameters are removed. The exponents differ by only
$1/24$, so the secondary term remains substantial at these cutoffs.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$Y$ & $D>0$ & Two terms & $D<0$ & Two terms\\
\midrule
100 & 1.55584 & 3.04507 & 1.49531 & 1.88611\\
300 & 2.32553 & 3.86008 & 2.19394 & 2.53051\\
1000 & 3.44201 & 4.97719 & 3.14590 & 3.43169\\
3000 & 4.68675 & 6.24819 & 4.25937 & 4.47518\\
5000 & 5.36368 & 6.93607 & 4.84115 & 5.04616\\
\bottomrule
\end{tabular}
\end{center}
For these numerical illustrations one can take
$0\le x<3\ell$ for each $\ell$, enumerate $D\equiv4x^2\bmod3\ell$
in $[-Y,Y]$, and add
\[
  \ell^{-1/2}\cos\left(2\pi
      \frac{(4x^3-3Dx)\bmod 27\ell^2}{27\ell^2}\right)
\]
to the entry for $D$. Remove squares before aggregating.
These finite comparisons play no role in the proofs.

\paragraph{Scope of the result.}
Applying Theorem~\ref{t:short} on $I=(Y/2,Y]$ shows
\[
     \max_{\substack{Y/2<D\le Y\\ D\notin\mathcal S}} F(D;Y)
                 \ \ge\ (c_0-o(1))Y^{1/6}.
\]
Thus one may take both the parameter and the cutoff to infinity
at comparable rates. The proof of Proposition~\ref{p:smooth}
uses only the nonvanishing of the cubic term. The second term
and the uniform interval estimate require the extra estimates
in the intervening sections.

\paragraph{Provenance.}
At the contributor's direction, OpenAI Codex developed the
argument and prepared the manuscript. Python was used to compare
the defining sums with the Fourier completion and to check the
constants numerically.

\end{document}